\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Reconstruction fibers of punctured linear codes}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universal Reconstruction Fibers of Punctured Linear Codes},
  pdfkeywords={linear codes, puncturing, Grassmann distance, common complements, decision trees}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\F}{\mathbb F}
\newcommand{\B}{\{0,1\}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\fib}{\mathcal F}
\newcommand{\hist}{\mathcal H}
\newcommand{\distG}{d_{\rm G}}
\newcommand{\distH}{d_{\rm H}}
\newcommand{\mcX}{\mathcal X}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\nonzero}{F^{\times}}
\begin{document}
\title{Universal Reconstruction Fibers\\of Punctured Linear Codes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which families of linear codes can be specified by giving their projections on selected coordinate sets? Over every finite field $\F_q$, we construct one isometric copy of the Boolean $m$-cube in a Grassmannian such that every nonempty subset is the complete solution set of a puncturing record. For $m\ge2$ the code dimension is $m$, which is optimal. Each prescribed answer has rank $m$ on $m+1$ coordinates. Both the code length and the number of observations specifying the full cube are $O(qm^2)$. In code dimension $k\ge2$, any full-rank record specifying the entire $m$-cube needs at least $1+m(q-1)$ observations, even with unrestricted widths. One further observation can exclude any pattern on a nonempty set of bits. We also represent each test in a finite deterministic observation system by one full-rank puncturing, preserving certificate and decision-tree costs when queries are restricted to the designated tests.
\end{abstract}


\section{Introduction}\label{sec:intro}

Suppose we know the restrictions of a linear code to several overlapping coordinate sets. If the code is not uniquely determined, what can the set of all possible codes look like? For example, could it consist of just two codes at the maximum possible distance, even though every observed restriction has full rank? We prove that one can prescribe much more. A single construction realizes the entire Boolean cube, and further observations select any prescribed nonempty subset without changing the codes that survive.

Let $F=\F_q$ be a finite field and write $[n]=\{1,\ldots,n\}$. A candidate is a subspace $C\in\Gr_k(F^n)$. Coordinates are labeled. We identify generator matrices with the same row space, and make no identification under permutations or rescalings of coordinates. A \emph{window} $W\subseteq[n]$ returns
\[
           C|_W=\pi_W(C)\subseteq F^W,
\]
where $\pi_W$ is coordinate projection. A record $\hist$ lists windows and prescribed answers $U_W$. Its \emph{fiber} is
\[
  \fib(\hist)=\{C\in\Gr_k(F^n): C|_W=U_W\ \text{for every }(W,U_W)\in\hist\}.
\]
A record is realizable if this fiber is nonempty. A code has full support if no coordinate vanishes identically on it. Our distance is the ambient Grassmann distance
\[
      \distG(C,D)=k-\dim(C\cap D),
\]
half the usual subspace distance on equal-dimensional spaces. We write $\distH$ for Hamming distance.

\begin{theorem}[A common realization of all Boolean fibers]\label{thm:main}
Fix $m\ge1$ and put $k=\max\{2,m\}$. Over every $F=\F_q$ there exist a length $n$, a realizable record $\hist_0$, and distinct codes $C_x$ indexed by $x\in\B^m$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item The complete fiber of $\hist_0$ is $\{C_x:x\in\B^m\}$. Every code in this fiber has full support, and
\begin{equation}\label{eq:isom}
                \distG(C_x,C_y)=\distH(x,y).
\end{equation}
\item For every nonempty $T\subseteq[m]$ and every $\beta\in\B^T$, there is a window $W_{T,\beta}$ with a prescribed answer $U_{T,\beta}$ such that
\begin{equation}\label{eq:select}
   C_x|_{W_{T,\beta}}=U_{T,\beta}
              \quad\Longleftrightarrow\quad x|_T\ne\beta .
\end{equation}
All windows in $\hist_0$ and all these additional windows have size $k+1$. Every prescribed answer has dimension $k$. A code excluded by \eqref{eq:select} may have smaller rank there.
\item Both $n$ and the number of windows in $\hist_0$ are $O(qk^2)$. Given $T,\beta$, the window and answer in \eqref{eq:select} can be constructed in time polynomial in $k,q$.
\end{enumerate}
In particular, every nonempty $S\subseteq\B^m$ occurs as the entire fiber of a record extending $\hist_0$, on the same coordinates and with the same map $x\mapsto C_x$.
\end{theorem}

If $S$ is specified by a conjunction of clauses, take one extra window per nontrivial clause. For a set given without a short description, one may exclude each word outside $S$. The polynomial bounds concern the common construction. For a fixed embedding of polynomial length that allows all selections at width $k+1$, some subsets require exponentially many further tests (Proposition~\ref{prop:length}). In fact $2^m$ additional windows are necessary and sufficient in a fixed collection from which to select all subfamilies when $m\ge2$ (Proposition~\ref{prop:catalogue}).

These counts refer to three different choices. The initial record fixes the cube. The available windows form a collection from which one selects a record for a particular subset. For the initial record alone, Proposition~\ref{prop:field} proves a lower bound of $1+m(q-1)$ windows when $k\ge2$.

The dimension bound is sharp for $m\ge2$ by the diameter of the cube. We classify the one-bit exception in Proposition~\ref{prop:dim}. The second main result, Theorem~\ref{thm:transfer}, realizes arbitrary finite observation systems. A single window of width $k+1$ can report an entire multibit answer. With the initial record given and queries restricted to these windows, the representation preserves the costs of fixed designs, certificates and adaptive strategies.

\subsection{A seven-coordinate example}\label{sec:small}

Here is a fiber with three elements over $\F_2$. Start with arbitrary rank-two generator matrices on positions $1,\ldots,7$, with columns $g_i$. The following table specifies six punctured codes. The second column gives the plane of local words $y$ on the indicated triple.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Window & Plane equation & Effect after normalization\\
\midrule
$1,2,3$ & $y_1=y_3$ & $g_3=g_1$\\
$1,2,4$ & $y_2=y_4$ & $g_4=g_2$\\
$1,3,5$ & $y_1=y_3$ & $g_5\notin\langle g_1\rangle$\\
$2,4,6$ & $y_2=y_4$ & $g_6\notin\langle g_2\rangle$\\
$1,5,7$ & $y_5=y_7$ & $g_7=g_5$\\
$5,6,7$ & $y_5=y_7$ & $g_5,g_6$ independent\\
\bottomrule
\end{tabular}
\end{center}
The first answer allows us to normalize $g_1,g_2$ to the standard basis. The first five answers then give exactly the row spaces of
\[
 \begin{pmatrix}
  1&0&1&0&x&1&x\\
  0&1&0&1&1&y&1
 \end{pmatrix},\qquad (x,y)\in\B^2 .
\]
The last plane is obtained precisely when $xy\ne1$. Thus the fiber has labels $00,01,10$. The two codes labeled $01$ and $10$ have zero intersection. The last window illustrates the main device of the proof. A repeated column fixes one relation in advance, and full rank makes it the only independent relation. This ensures that all permitted inputs produce the same plane.

\subsection{Related work and scope}

Pimentel-Alarc\'on, Boston and Nowak~\cite{pnb} give uniqueness conditions for a generic real subspace from coordinate projections. Over a finite field, even a record with full-rank projections can have many solutions. Two established constructions help describe this ambiguity.

\lead{The common ambient space}
For a realizable record with rank-$k$ answers set
\begin{equation}\label{eq:common}
 E=\bigcap_{(W,U_W)\in\hist}\pi_W^{-1}(U_W),\qquad
 N_W=E\cap\ker\pi_W .
\end{equation}
Every solution lies in $E$. Since one solution exists, $\pi_W(E)=U_W$. When the windows cover all coordinates, $E$ is exactly the lift of any solution over the downward closure of the windows in the sense of Freij-Hollanti and Kuznetsova~\cite[Definition~1.2]{fk}. Adding the implied projections on smaller sets leaves $E$ unchanged. Inside $E$, the required $k$-spaces are precisely the common complements of the $N_W$, since each $N_W$ has codimension $k$. Gruica and Ravagnani~\cite{gr} study counts of common complements. Our inverse problem asks which entire families of complements can be specified by coordinate windows of one width.

\lead{Rank constraints and prescribed answers}
Harvey, Karger and Yekhanin~\cite[Lemmas~5--9]{hky} encode Boolean constraints by simultaneous matrix nonsingularity. Their determinant test includes the condition $1-xy\ne0$ used above. In rank-three matrix completion, Shitov~\cite[Lemma~11]{shitov} recovers solutions of polynomial systems after normalization. Simas~\cite[Theorem~5.12]{simas} reduces Boolean satisfiability to the existence of a line in a given binary space that avoids specified projection kernels. In that construction two satisfying assignments can project to different lines on a clause. For instance, on a clause with three positive literals the vectors $100$ and $010$ are both nonzero. Here \emph{all} accepted assignments must give the same prescribed subspace on each window. The record must also exclude every unintended $k$-space in the full Grassmannian. The repeated column in Section~\ref{sec:small} addresses the first requirement. The normalization and forced columns in Sections~\ref{sec:local} and~\ref{sec:clause} address the second.

Other universality results use different correspondences. Cartwright's version of Mn\"ev universality~\cite[Theorem~5.3]{cartwright} uses an open subset of a product with affine space and a surjective projection. Dougherty, Freiling and Zeger~\cite{dfz} compare solvability of polynomial systems and linear networks over fields. Here each permitted word has exactly one code over the given field.

\lead{Distance and observation costs}
The lifting identity of Silva, Kschischang and K\"otter~\cite[Proposition~4]{skk} already gives an isometric embedding by lifting diagonal Boolean matrices. We must retain that distance through the auxiliary columns needed to enforce the complete fiber. We use ambient distance, even if the fiber is disconnected. For intrinsic distances in graphs of codes under dual-distance conditions see Cardinali, Giuzzi and Kwiatkowski~\cite{cgk}. The testing costs in Section~\ref{sec:transfer} are standard in decision-tree problems~\cite{cls}. The representation question is whether one ordinary puncturing can realize each test, including all of its outcomes.

\section{Forcing two exact column values}\label{sec:local}

Throughout the construction $k\ge2$. Put $H=F^k$, with basis $d_1,\ldots,d_k$. Write a generator matrix as a list of columns in $H$. A window of size $k+1$ and rank $k$ has a one-dimensional space of column relations. If $r$ spans that space, the answer is exactly the hyperplane of local words orthogonal to $r$. Consequently, a fixed relation together with rank $k$ specifies the entire answer. In writing windows as lists we use the displayed order on the labeled positions.

\subsection{Reference positions and fixed columns}

Reserve an ordered set $I$ of $k$ reference positions. To fix a nonzero vector $h\in H$ at a new position $p$, prescribe the answer
\begin{equation}\label{eq:anchor}
         \row[\,I_k\mid h\,]\qquad\text{on }I\cup\{p\}.
\end{equation}
Include at least one such window. Its projection onto $I$ is $F^I$, so every compatible code has a unique generator matrix with the identity on $I$. In this matrix the window forces exactly $h$ at $p$. We call such a position an \emph{anchor}. Each use of a fixed vector may employ a fresh anchor, even when the same vector has already occurred. A copy always occupies a distinct position.

\begin{lemma}[Hyperplane tests]\label{lem:test}
Let $L=\ker\ell$ be a hyperplane of $H$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item One window besides its anchor windows can impose $v\notin L$ on a column $v$.
\item If $g\in L$, one such window on a pair of columns $v,w$ can impose exactly the conditions $v\notin L$ and $w=v+g$.
\end{enumerate}
In either case the prescribed answer has rank $k$ and is independent of the permitted value of $v$.
\end{lemma}
\begin{proof}
Take fixed positions for a basis $h_1,\ldots,h_{k-1}$ of $L$. A reference position can serve directly when its value is the required basis vector. Use anchors for the rest. In (a), adjoin a copy of $h_1$ and the column $v$. Prescribe the hyperplane equating the two copies. It is the full answer precisely when the rank is $k$, equivalently when $v\notin L$.

In (b), adjoin $v,w$ to these basis positions. Write $g=\sum_j\lambda_jh_j$ and prescribe the hyperplane given by the column relation
\[
                 w-v-\sum_j\lambda_jh_j=0 .
\]
Equality to this hyperplane forces the relation. Under that relation the rank is $k$ exactly when $v\notin L$. The case $g=0$ makes a copy of $v$.
\end{proof}

\begin{lemma}[Two directions]\label{lem:directions}
For independent $A,B\in H$, a family of $(k-1)(q-1)$ tests of Lemma~\ref{lem:test}\textup{(a)} suffices to impose
\[
                      v\in\nonzero A\ \cup\ \nonzero B .
\]
\end{lemma}
\begin{proof}
Extend $A,B$ to a basis and denote the dual basis by $A^*,B^*,f_3,\ldots,f_k$. Use the following functionals, with $t$ running through $\nonzero$:
\[
        A^*+tB^*,\qquad A^*+B^*+tf_j\quad(3\le j\le k).
\]
A permitted column must give a nonzero value for each functional. In particular $(A^*+B^*)(v)\ne0$. If $f_j(v)\ne0$, a suitable nonzero $t$ makes the second functional vanish. Thus $v$ lies in the span of $A,B$. The first family rules out both the zero vector and any vector whose two coefficients are nonzero. Conversely, every nonzero vector on either line passes all tests.
\end{proof}

\subsection{Eliminating the scalar ambiguity}

For $i\in[m]$, set $a_i=d_{i+1}$ with $d_{k+1}=d_1$. The desired principal column for bit $i$ is
\begin{equation}\label{eq:principal}
                        v_i=a_i+x_i d_i,\qquad x_i\in\B .
\end{equation}
A restriction to two directions leaves a free scalar when $q>2$. Two translates remove it.

\begin{lemma}[A Boolean column]\label{lem:boolean}
For independent $a,d\in H$ there is a common record on a principal column $v$ and two auxiliary columns $u^-,u^+$, using also reference positions and anchors, whose only possible normalized triples are
\[
        (v,u^-,u^+)=(a+xd,\ a+(x-1)d,\ a+(x+1)d),\qquad x\in\B .
\]
\end{lemma}
\begin{proof}
For each of $v,u^-,u^+$ apply Lemma~\ref{lem:directions} to the indicated pair of values as $x$ ranges over $\B$. Each pair is independent, since the two vectors differ by $d$ and the first has coefficient one on $a$. Choose a hyperplane containing $d$ and missing $a$. Use Lemma~\ref{lem:test}(b) twice to impose $u^\pm=v\pm d$.

If $v=\alpha a$, then $u^-=\alpha a-d$ must be a nonzero multiple of $a-d$ or $a$. Its $d$-coefficient excludes the second choice, and the first forces $\alpha=1$. If $v=\alpha(a+d)$, then $u^+=\alpha a+(\alpha+1)d$ must be a nonzero multiple of $a+d$ or $a+2d$. The first option would give $\alpha+1=\alpha$. The second gives $\alpha+1=2\alpha$, again forcing $\alpha=1$. Conversely both displayed triples pass every test. The argument applies also in characteristic two, where the two auxiliary columns have equal values at distinct positions.
\end{proof}

We apply this lemma independently to every pair $a_i,d_i$. The columns $a_i$ are fixed basis vectors, so sharing directions between different variables imposes no condition on their bits. Both $v_i$ and $u_i^-=v_i-d_i$ will be used as sources for further translations.

\section{Selecting exactly the permitted words}\label{sec:clause}

The principal columns already give an isometric copy of the cube. To select a subfamily we need to make a whole forbidden pattern visible in one window. We first prepare columns whose values are determined by one bit each. All these preparations are independent of which subfamily will be requested.

\begin{lemma}[Preparing columns]\label{lem:prepare}
Fix $i\in[m]$, $p\in[k]\setminus\{i\}$, a sign $s\in\{1,-1\}$ and $z\in\B$. With one application of Lemma~\ref{lem:test}\textup{(b)} we can force a new column
\begin{equation}\label{eq:copy}
                  w=s d_p+(x_i-z)d_i
\end{equation}
from the Boolean triple of bit $i$. The observation allows both bit values and uniquely determines $w$ for each.
\end{lemma}
\begin{proof}
Write $a=a_i$, $d=d_i$, $x=x_i$. We choose a source column $v'$ and a functional $\ell$ that vanishes on the constant displacement $w-v'$ and is nonzero on both possible values of $v'$.

If $d_p\ne a$, use $v'=a+xd$ and put $\ell(a)=1$, $\ell(d)=0$, $\ell(d_p)=s$. These prescriptions are consistent on three distinct basis vectors and give $\ell(w)=\ell(v')=1$. If $d_p=a$ and $s=1$, the same source and the first two prescriptions suffice.

It remains to treat $d_p=a$ and $s=-1$. Use
\[
     v'=a+(x-(1-z))d,\qquad
     \ell(a)=1,\qquad \ell(d)=2(1-2z).
\]
The source is $u_i^-$ for $z=0$ and $v_i$ for $z=1$. Here
\[
       w-v'=-2a+(1-2z)d,\qquad \ell(w-v')=0 .
\]
As $x$ varies, $\ell(v')$ takes values in $\{1,-1\}$. These are nonzero in every characteristic. In all cases extend $\ell$ by zero on the unspecified basis vectors and use the hyperplane $\ker\ell$.
\end{proof}

\lead{The common record}
Use reference positions, the Boolean triples of Section~\ref{sec:local} and two separately forced copies of every column in \eqref{eq:copy}. Include the corresponding anchor windows. This defines $\hist_0$. All shifts are enforced from the original triples, so none of the new columns is a free choice. All columns are nonzero. For every $x\in\B^m$ the construction specifies a normalized generator matrix $G_x$, and every compatible matrix in normalized form arises this way. Distinct words give distinct matrices by \eqref{eq:principal}, hence distinct codes $C_x=\row G_x$.

\begin{lemma}[One forbidden pattern]\label{lem:forbid}
The codes just constructed satisfy \eqref{eq:select} for every nonempty $T\subseteq[m]$.
\end{lemma}
\begin{proof}
If $T=\{i\}$, use the reference positions and $v_i$, prescribing the graph of $a_i+(1-\beta_i)d_i$ as in \eqref{eq:anchor}. This accepts exactly the desired value.

Otherwise order $T$ cyclically, with predecessor $p(i)$ at position $i$. For each $i\in T$ put
\[
 s_i=1-2\beta_i,\qquad
 \epsilon_i=\mathbf 1_{\{x_i=\beta_i\}},\qquad e_i=s_i d_i .
\]
The identity $x_i-(1-\beta_i)=-s_i\epsilon_i$ holds for each pair of Boolean values. Hence the prepared column with parameters $p(i),s_{p(i)},1-\beta_i$ is
\begin{equation}\label{eq:cycle}
             w_i=e_{p(i)}-\epsilon_i e_i.
\end{equation}
Read these $|T|$ columns, the $k-|T|$ reference columns indexed outside $T$, and the second copy of one of the chosen $w_i$. Prescribe the hyperplane on which the two copies agree.

Before adjoining the second copy, the $k$ columns are independent exactly when the $w_i$ are independent in the span of the $e_i$, $i\in T$. In a relation $\sum_{i\in T}\lambda_i w_i=0$, the coefficient of $e_i$ gives
\[
                \lambda_{\operatorname{succ}(i)}=\epsilon_i\lambda_i .
\]
A single zero among the $\epsilon_i$ forces every coefficient to vanish. If all are one, the solutions are exactly the constant coefficient vectors, a one-dimensional space. The window therefore has rank $k$ exactly when $x|_T\ne\beta$. In that case the prescribed equality is the only independent relation, and the whole answer agrees with the required hyperplane. The second copy is available even when $|T|=k$ and no reference columns remain in the window.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The common record and Lemma~\ref{lem:forbid} give the claimed fibers. In particular, to select $S$ one may take $T=[m]$ once for each forbidden word. Every word of $S$ is a witness to realizability. All other codes are excluded either by $\hist_0$ or by one of the extra windows.

Write $G_x=[I_k\mid M_x]$, using the same coordinate order throughout. A vector common to $C_x$ and $C_y$ must have the same coefficient row on the reference positions. Thus the rows producing common vectors form the left kernel of $M_x-M_y$, giving
\begin{equation}\label{eq:rank}
            k-\dim(C_x\cap C_y)=\rk(M_x-M_y).
\end{equation}
Anchor differences vanish. Each other column difference is $(x_i-y_i)d_i$ for its own bit $i$, and every bit occurs in a principal column. The column space of the difference is precisely $\spn\{d_i:x_i\ne y_i\}$. This proves \eqref{eq:isom}.

\lead{Size of the common construction}
Write $D=3m(k-1)(q-1)$ for the number of direction tests. There are $2m$ translations in the Boolean triples and at most $8m(k-1)$ more for the prepared columns. Set $R=2m+8m(k-1)$.

We can use the reference positions to supply most of each hyperplane basis. The functionals defining the auxiliary hyperplanes in Lemma~\ref{lem:test} can all be chosen with at most two nonzero standard coordinates. For a direction test the two inputs are $A=a_i+t_0d_i$ and $B=a_i+(t_0+1)d_i$ for some $t_0\in F$. Extend them by the standard vectors outside their coordinate plane. Then $A^*,B^*$ are supported on that plane and $A^*+B^*$ is the coordinate functional selecting $a_i$. Each of the functionals in Lemma~\ref{lem:directions} therefore has support at most two. For the shifts by $\pm d_i$, choose the functional selecting $a_i$. The choices made in Lemma~\ref{lem:prepare} also have support at most two.

Let $S_\ell=\{j:\ell(d_j)\ne0\}$. Use the actual reference positions $d_j$ for $j\notin S_\ell$. For $S_\ell=\{a,b\}$ add one fresh anchor for
\[
                    d_b-\frac{\ell(d_b)}{\ell(d_a)}d_a .
\]
This gives a basis of $\ker\ell$ in either support size. For a direction test also fix a fresh copy of the first basis column. Thus each direction test costs at most two anchors and each translation at most one. The copied position is distinct, and all variable positions are outside $I$. At least one copy is made, so normalization is enforced. Reusing reference positions leaves all the preceding arguments unchanged.

Counting the anchors and their individual reference windows gives
\begin{equation}\label{eq:size}
 n\le k+3m+8m(k-1)+2D+R,\qquad |\hist_0|\le 3D+2R .
\end{equation}
Both bounds are $O(qk^2)$. They count positions and windows, respectively. Writing down the entries of a window takes additional space. Given arithmetic and enumeration in $F$, construction uses polynomially many operations in $k$ and $q$. The bound is in the field order $q$ itself.
\end{proof}

\begin{corollary}[Conjunctive descriptions]\label{cor:cnf}
If a satisfiable formula in conjunctive normal form on $m$ variables has $h$ clauses, its satisfying assignments form an isometric fiber using at most $h$ windows beyond $\hist_0$. The record can be written from the formula alone. A supplied satisfying assignment also gives a compatible generator matrix in polynomial time in $k,q$ and the formula length.
\end{corollary}
\begin{proof}
Discard tautologies and repeated literals. Each remaining clause forbids one word on a nonempty set of variables. Use Lemma~\ref{lem:forbid} for that word. All prescribed hyperplanes are known without choosing a satisfying assignment. If a witness is supplied, evaluating the normalized columns produces the matrix.
\end{proof}

\section{Dimension, selection and record size}\label{sec:limits}

\subsection{Dimension and selection at a fixed embedding}

\begin{proposition}[Least uniform dimension]\label{prop:dim}
Over $F=\F_q$ let $K_q(m)$ be the least positive dimension in which every nonempty subset of $\B^m$ can be realized isometrically as a complete fiber of full-support codes, with every observation of rank $k$ and width $k+1$. The length and the record may depend on the subset. Then
\[
 K_q(m)=
 \begin{cases}
 m,&m\ge2,\\
 1,&m=1,\ q=3,\\
 2,&m=1,\ q\ne3 .
 \end{cases}
\]
The same values hold if a single embedding and a common initial record are required for all subsets.
\end{proposition}
\begin{proof}
The opposite corners of $\B^m$ have distance $m$. Two $k$-subspaces have Grassmann distance at most $k$, so Theorem~\ref{thm:main} gives equality for $m\ge2$.

For $m=1$ it remains to decide when the complete fiber of a rank-one record on pairs can contain exactly two lines, both of full support. An empty record gives just one line in length one and includes a line with a zero coordinate in larger length. For a nonempty record form the graph of the observed pairs. An isolated position could be set to zero in a compatible generator, leaving every answer unchanged and at least one nonzero coordinate. Thus there are no isolated positions. Within each connected component the pair readings fix the ratios of all entries of the generator. Given one solution, all others are obtained by scaling each component independently by a nonzero scalar. Factoring out the one global scalar leaves $(q-1)^{c-1}$ lines for $c$ components.

This number is two exactly for $q=3$, $c=2$. In this case prescribe the two diagonal lines on the pairs $\{1,2\}$ and $\{3,4\}$. The two lines have representatives $(1,1,1,1)$ and $(1,1,-1,-1)$. Their distance is one, and prescribing either answer on $\{1,3\}$ selects the corresponding singleton.
\end{proof}

\begin{proposition}[A smallest collection of additional windows]\label{prop:catalogue}
Suppose a common initial record has fiber $X$ of size $M\ge3$. A fixed collection of further windows that suffices to select every nonempty subset of $X$ by prescribing answers on some of them must contain at least $M$ windows. For the embedding of Theorem~\ref{thm:main} with $m\ge2$, the minimum is exactly $2^m$.
\end{proposition}
\begin{proof}
For each $x\in X$, select $X\setminus\{x\}$. At least one window in its selecting record must have a common answer on $X\setminus\{x\}$ and a different answer on $x$. The same window cannot do this for a second $y\ne x$. Indeed, choose $z$ different from both. The two common answers must each equal the answer at $z$, which forces equality at $x$ as well. This proves the lower bound. For the cube use just the windows in \eqref{eq:select} with $T=[m]$, one for each word.
\end{proof}

The collection is shared by all selections. A single selection may have a short description, as in Corollary~\ref{cor:cnf}. For $M=2$, one window distinguishing the two codes suffices if either answer can be prescribed.

A width-$k$ observation can distinguish codes by a rank drop, but two distinct answers of rank $k$ require width at least $k+1$. In Lemma~\ref{lem:forbid}, the accepted words give a common full-rank answer. The rank drop on rejected words with $|T|\ge2$ is forced by the metric alone.

\begin{proposition}[Rank at a rejected word]\label{prop:drop}
Let $x\mapsto C_x$ be any isometric embedding of $\B^m$ into $\Gr_k(F^n)$. Suppose that on some window $W$ two different Hamming neighbors of $x$ have the same answer $U$ of dimension $k$. Then
\[
         C_x|_W\subseteq U,\qquad \dim(C_x|_W)\ge k-1 .
\]
In particular, if \eqref{eq:select} holds with $\dim U_{T,\beta}=k$ and $|T|\ge2$, then every $x$ with $x|_T=\beta$ gives rank exactly $k-1$ on that window.
\end{proposition}
\begin{proof}
Write $y,z$ for the two neighbors. The subspaces $C_x\cap C_y$ and $C_x\cap C_z$ are hyperplanes in $C_x$. They are distinct since $\distG(C_y,C_z)=2$. Thus they span $C_x$, and their projections lie in $U$. Also $\pi_W$ is injective on $C_y$, so the projection of $C_x\cap C_y$ has dimension $k-1$.

For the last assertion flip two different bits of $T$ separately. Both neighbors give $U_{T,\beta}$. The answer at $x$ lies in this space and differs from it, proving the precise rank.
\end{proof}

For a single bit the two full-rank answers in Lemma~\ref{lem:forbid} are different. For two or more bits, even widening the window cannot make a test of the stated form full rank on the whole cube.

There is also a lower bound on the length of an individual selecting record, even if every window of the given width is available.

\begin{proposition}[Length at a fixed embedding]\label{prop:length}
Fix $M$ labeled codes of length $n$ in one initial fiber of size $M$. If every nonempty subset can be selected using at most $t$ further windows of width $k+1$, then
\[
              \left(1+M\binom{n}{k+1}\right)^t\ge 2^M-1 .
\]
For any family of such embeddings allowing every selection, with $M=2^m$, $k=m\ge2$ and $n=m^{O(1)}$, the maximum over nonempty subsets of the minimum number of further width-$(k+1)$ windows is $\Omega(2^m/(m\log m))$.
\end{proposition}
\begin{proof}
Each chosen window has at most $M$ answers on the initial fiber. Count ordered lists of window-answer pairs and pad shorter lists with a null symbol. Each list selects at most one subset. Taking logarithms and using $\binom{n}{k+1}\le n^{k+1}$ gives the last assertion.
\end{proof}

\begin{corollary}[Adjacency within a fiber]\label{cor:graph}
Every induced subgraph of the $m$-cube on a nonempty vertex set occurs as the graph joining compatible codes at Grassmann distance one. In particular, for each $m\ge2$ there is a fiber of two $m$-dimensional codes whose intersection is $\{0\}$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:isom} to the chosen vertex set, and for the last assertion take the two opposite corners.
\end{proof}

\subsection{How the field order enters the initial record}

The $O(qk^2)$ count in \eqref{eq:size} concerns the common record, before a subfamily is selected. Its linear dependence on $q$ for fixed $m$ is necessary. The proof uses the affine hyperplane covering bound of Jamison and Brouwer--Schrijver~\cite{jamison,bs}. We include the short polynomial argument for the version we need.

\begin{proposition}[Initial record size]\label{prop:field}
Let $\hist$ be a nonempty record with rank-$k$ answers over $\F_q$, $k\ge2$. Suppose its complete fiber is isometric to $\B^m$, $m\ge1$. With $E$ as in \eqref{eq:common}, put $r=\dim E-k$. Then
\begin{equation}\label{eq:field}
           |\hist|\ \ge\ 1+r(q-1)\ \ge\ 1+m(q-1).
\end{equation}
This bound permits arbitrary window widths.
\end{proposition}
\begin{proof}
Two opposite vertices have distance $m$, so their sum has dimension $k+m$ and lies in $E$. In particular $r\ge m$ and $k\ge m$.

Fix $C$ in the fiber. Its $m$ neighbors intersect it in hyperplanes. Since $(q^k-1)/(q-1)>k$ for $k\ge2$, there exists a hyperplane $A$ in $C$ distinct from all these intersections. Fix $c\in C\setminus A$. Choose one recorded window $W_0$ and set $N=E\cap\ker\pi_{W_0}$. We have $E=C\oplus N$ and $\dim N=r$. For $v\in N$ form
\[
                  L_v=A+\langle c+v\rangle .
\]
Each $L_v$ gives the prescribed answer on $W_0$. For $v\ne0$ it meets $C$ exactly in $A$. It would therefore be a neighbor of $C$ if it belonged to the fiber, contrary to the choice of $A$.

For any other recorded window $W$, projection sends $E$ into $U_W$ and sends $A$ injectively onto a hyperplane of $U_W$. Choose a linear functional $\lambda_W$ on $U_W$ vanishing there with $\lambda_W(\pi_W c)=1$. The answer of $L_v$ equals $U_W$ exactly when
\[
                 1+\lambda_W(\pi_W v)\ne0 .
\]
Thus the product of these affine factors is one at the origin of $N$ and zero at every other point. In coordinates on $N$, reduce powers by $X_i^q=X_i$. The result is the unique polynomial of degree below $q$ in each variable representing this function. Uniqueness follows by successive univariate interpolation. The reduced polynomial must therefore be
\[
                    \prod_{i=1}^r(1-X_i^{q-1}).
\]
Reduction cannot increase total degree. The original product has at most $|\hist|-1$ factors of degree at most one, giving \eqref{eq:field}.
\end{proof}

For the full cube, a record with no windows cannot suffice. Indeed, the sum of opposite codes forces $n\ge k+m$, and the entire Grassmannian then contains a triangle for $k\ge2$. For example, three distinct $k$-spaces through a fixed $(k-1)$-space inside a $(k+1)$-space are pairwise adjacent. Together with Theorem~\ref{thm:main}, \eqref{eq:field} gives order $\Theta_m(q)$ for the minimum number of full-rank observations realizing the whole cube at $k=\max\{2,m\}$ as $q$ grows. The bounds do not settle the optimal joint dependence on $m$ and $q$. The restriction $k\ge2$ matters. The two pairs over $\F_3$ in Proposition~\ref{prop:dim} give a one-cube with just two observations when $k=1$.

\section{Realizing finite systems of observations}\label{sec:transfer}

Let $\mcX$ be a nonempty finite set of objects and let
\[
          f_j:\mcX\longrightarrow Y_j,\qquad c_j\ge0
                         \quad (j\in J)
\]
be a finite menu of deterministic tests with their costs. Index the tests by positive integers. We may replace $Y_j$ by the image of $f_j$. A target is a map $\tau:\mcX\to Z$. Identification is the case $\tau(x)=x$. Different objects may agree on every test.

A certificate for a specified object $x$ is a set of tests whose answers at $x$ force $\tau(x)$. A fixed design must have this property simultaneously at every object. An adaptive strategy is a finite decision tree, with an available test at each internal vertex, children indexed by reachable answers, and the correct target value at each leaf. Cost is added along the actual path. We consider both the maximum over inputs and the expectation under a given prior, always requiring correctness at every input. The infimum over an empty class of feasible procedures is $+\infty$.

\begin{theorem}[One puncturing per test]\label{thm:transfer}
Over any finite field there are a realizable initial record $\hist_*$, a bijection $x\mapsto D_x$ from $\mcX$ onto its complete fiber, and a designated menu of distinct further windows $P_j$ with costs $c_j$. All codes in the fiber have full support. All initial windows and all menu windows have size $k+1$ and rank $k$ on every $D_x$. For each $j$ there is an injection $\psi_j$ from $\im f_j$ into the set of local codes such that
\begin{equation}\label{eq:intertwine}
                   D_x|_{P_j}=\psi_j(f_j(x)).
\end{equation}
One can take $k=\max\{2,m\}$, where
\begin{equation}\label{eq:bits}
  m=b_0+\sum_{j\in J} b_j,\quad
  b_0=\max\{1,\lceil\log_2|\mcX|\rceil\},\qquad
  b_j=\lceil\log_2|\im f_j|\rceil .
\end{equation}
Here $b_0$ denotes the object-label length.

Conditional on $\hist_*$ and with additional queries restricted to this menu, the target $D_x\mapsto\tau(x)$ has exactly the original optimal certificate costs at every object, fixed-design cost, deterministic adaptive worst-case cost and optimal expected cost for every transported prior.
\end{theorem}

The key point is that a nonconstant test with $b_j>0$ output bits should be charged only once. We encode the entire block in one additional column which is already determined by the initial record.

\begin{lemma}[Reading a block]\label{lem:block}
Let $\varnothing\ne B\subseteq[m]$ with $B\ne[k]$. The column
\[
                        z_B=\sum_{i\in B} v_i
\]
is nonzero for every assignment. A single new window forces this column uniquely for each assignment. The prescribed answer is the same for all assignments. A subsequent window consisting of $I$ and this column reports exactly $(x_i)_{i\in B}$.
\end{lemma}
\begin{proof}
For $i=1,\ldots,k$, write $a_i=d_{i+1}$ with cyclic indices. Take a column $b_i'=v_i$ if $i\in B$, and take the reference column $b_i'=a_i$ otherwise. These $k$ columns form a basis. Indeed, in a relation $\sum_i t_i b_i'=0$, comparison at $d_i$ gives
\[
 t_{i-1}=
 \begin{cases}
    -x_i t_i,&i\in B,\\
    0,&i\notin B .
 \end{cases}
\]
Starting at any omitted index forces all coefficients to vanish. In particular the nonempty sum defining $z_B$ cannot be zero.

Include the $k$ basis positions just chosen and a fresh position $p$ in a window. Prescribe the hyperplane whose defining relation expresses the column at $p$ as $\sum_{i\in B} b_i'$. This answer is constant and forces the required sum uniquely. On $I\cup\{p\}$ the row space recovers $z_B$ itself by normalization. Subtracting $\sum_{i\in B}a_i$ leaves $\sum_{i\in B}x_i d_i$, which determines exactly the required block.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Choose an injective binary object label $a(x)$ of length $b_0$ and injective encodings $\eta_j$ of the images of the tests, of lengths $b_j$. Constant tests use the empty word. In a fixed order of the labels form the set of strings
\begin{equation}\label{eq:strings}
 S=\{\xi(x):x\in\mcX\},\qquad
 \xi(x)=\big((\eta_j(f_j(x)))_{j\in J},a(x)\big)\in\B^m .
\end{equation}
Apply Theorem~\ref{thm:main} to $S$. This first step restricts the cube to the graph of the encoded tests on the object labels. Its selecting windows belong to the initial record. The subsequent menu windows need full rank only on the resulting codes, and serve a different purpose from the selectors in Proposition~\ref{prop:drop}.

 Each nonempty output block $B_j$ omits at least one index because of the object label. Apply Lemma~\ref{lem:block} with a fresh position $p_j$ and include its forcing window in $\hist_*$. Take $P_j=I\cup\{p_j\}$. The forcing window uses a principal position for every bit of the block, so it differs from $P_j$. A constant test can instead use $k+1$ private anchors with values $d_1,\ldots,d_k,d_1$, fixed individually by \eqref{eq:anchor}. Its menu window consists of these private positions only.

Every resulting code $D_x$ is unique, since the added positions are forced. Conversely, a candidate for the extended record has rank $k$ already on $I$. Deleting the new positions therefore leaves a candidate of the original dimension satisfying the record for $S$. This proves bijectivity and also shows why extra columns cannot introduce hidden solutions. Full support and \eqref{eq:intertwine} follow from the block lemma and the construction of the constant tests.

For any $A\subseteq J$ the two conditional fibers correspond under $x\mapsto D_x$, since
\begin{equation}\label{eq:fiber}
 \{y:f_j(y)=f_j(x)\ \forall j\in A\}
 =
 \{y:D_y|_{P_j}=D_x|_{P_j}\ \forall j\in A\}.
\end{equation}
Thus all feasible certificates and fixed designs correspond label by label, with unchanged costs. At a node of a decision tree the same correspondence identifies the current objects. Replace the test by its designated window and relabel the edges using $\psi_j$. Induction on the depth identifies all reachable branches. Conversely each such edge can be relabeled by the inverse on the image of $\psi_j$. Every path has exactly its original cost in both directions, proving the two adaptive assertions, including infeasibility.
\end{proof}

\subsection{Boundaries of the transfer}

\lead{Distances}
The set of test labels $\Delta(x,y)=\{j\in J:f_j(x)\ne f_j(y)\}$ is unchanged by \eqref{eq:intertwine}. This also preserves inclusion-minimal such sets, globally or for fixed $x$. The metric on the codes counts changed \emph{bits}. The added sums have differences in the span of the directions of the changed bits. The original principal columns still span that space. Consequently
\begin{equation}\label{eq:augmented}
 \distG(D_x,D_y)=\distH(\xi(x),\xi(y))
  =\distH(a(x),a(y))+\sum_{j\in J}\distH(\eta_j(f_j(x)),\eta_j(f_j(y))).
\end{equation}
The object labels alone may have smaller distances.

\lead{The role of the menu}
The comparison starts with the initial record already known. Its acquisition cost is outside the comparison. All additional optimization is over the designated windows. Other puncturings can reveal much more. For example, if all tests are constant and there are two objects, the menu cannot distinguish them. Reading $I$ together with a principal column for a differing object bit distinguishes them immediately.

\lead{Size of an explicit realization}
For a table of $M$ distinct strings of length $m$ one can avoid enumerating the complement of $S$. Take the tree of prefixes of the strings. At each occurring prefix of length less than $m$, exclude each missing one-bit extension by a single prefix clause. Every word outside $S$ has a first missing prefix, and each proper prefix in the tree has at least one child. There are at most $1+M(m-1)$ such clauses. 
For the menu, let $J_0$ be the set of constant tests. The number of new positions and the number of additional forcing windows are each
\[
               |J\setminus J_0|+(k+1)|J_0|.
\]
Together with \eqref{eq:size}, this gives a polynomial bound in $Mm+|J|$ and $q$ for the combinatorial construction. Prices are carried along as given. The label count matters. Even for one object and arbitrarily many constant tests we have $m=1$ and $k=2$, yet distinct windows require $\binom n3\ge |J|$.

\lead{Circuit descriptions}
If the valid object labels and the output bits are specified by bounded-fan-in Boolean circuits, introduce one variable per gate, impose each truth table by clauses and force the validity bit to equal one. Use separate copies of the output bits for the test blocks, with equality enforced by two clauses per copy. For an acyclic deterministic circuit the gate values extend each valid assignment uniquely. The bit count for that construction includes the additional variables, as does the Hamming distance.

\clearpage
\section{A menu example and finite checks}\label{sec:example}

The target is to identify one of four equally likely objects $(x,y)\in\B^2$. For unit cost per query, offer the tests $f=x\mathbin{\mathrm{XOR}}y$, $g=(x,xy)$ and a constant. The following four-bit encoding makes both nonconstant outputs available as blocks. The object itself is recovered from the first and last bits.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Object & Encoded word $(x,xy,f,y)$ & $f$ & $g$ \\
\midrule
$00$ & $0000$ & $0$ & $00$\\
$01$ & $0011$ & $1$ & $00$\\
$10$ & $1010$ & $1$ & $10$\\
$11$ & $1101$ & $0$ & $11$\\
\bottomrule
\end{tabular}
\end{center}
Apply Theorem~\ref{thm:main} to the four words and Lemma~\ref{lem:block} to $\{3\}$ and $\{1,2\}$. The two menu columns are
\[
             z_f=d_4+f d_3,\qquad
             z_g=d_2+d_3+x d_1+xy d_2 .
\]
The formula for $z_g$ is injective in the pair $(x,xy)$ even in characteristic two. Use five private anchors for the constant test as in Theorem~\ref{thm:transfer}. Each query uses five positions. This encoding reuses object bits and is one bit shorter than the general concatenation in \eqref{eq:strings}.

In table order the minimum certificate sizes are $2,2,1,1$. The first two objects have no unique single answer, while $g$ identifies each of the last two. Both nonconstant tests are necessary for a fixed design. Asking $g$ first identifies two objects immediately. The other two require $f$. This gives worst-case cost $2$ and mean cost $3/2$. The worst-case bound is optimal because no single test separates the four objects. For the mean, starting with $f$ leaves two objects at either child, and a constant test makes no progress. Starting with $g$ requires another test with probability $1/2$. Thus the mean is also optimal.

\subsection*{Reproducible checks}
A Python 3.9+ program is included after the end of the document in the \LaTeX{} source. It uses only the standard library and compares reduced row echelon forms over $\F_2,\F_3,\F_4,\F_5$. For Section~\ref{sec:small} it starts with all $2{,}667$ planes in $\F_2^7$. The six observations leave $256,64,32,16,4,3$ planes successively. For the rank-one case of Proposition~\ref{prop:dim} it groups all lines, including those with zero entries, by their rank-one answers on all choices of observed pairs up to length four. Of $9{,}836$ realizable records, $4{,}024$ have only full-support solutions. Exactly twelve of these have two solutions, all over $\F_3$.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Further checks across the four fields & Cases\\
\midrule
Patterns $(T,\beta)$ on the sixteen common arrays & $464$\\
Distinct coordinate windows, counted separately per array & $424$\\
Pattern and word pairs checked against the prescribed answer & $6{,}096$\\
Nonempty subsets selected by intersecting acceptance sets & $263{,}232$\\
Points on the affine families used to test \eqref{eq:field} & $1{,}270$\\
Admissible blocks and assignments on those blocks & $92$ and $352$\\
Ordered distance comparisons in separate record tests & $26{,}168$\\
Object and menu-subset pairs in the example & $128$\\
\bottomrule
\end{tabular}
\end{center}
For each field and $1\le m\le4$, the same array serves every pattern. The two singleton patterns at one bit use the same window with different answers. The program checks \eqref{eq:size}, verifies the rejected ranks and tests every block allowed by Lemma~\ref{lem:block}. For \eqref{eq:field} it adds a common row vector to all generator rows at the zero word, varying one field element per bit on the associated columns. Only the zero perturbation survives. The larger checks use the forced-column reductions, with separate exhaustive tests of the local constraints. They do not enumerate the entire ambient Grassmannian. The optional \texttt{-{}-cross-check} run verifies patterns, blocks and the menu independently over the same fields and also over $\F_7,\F_8,\F_9$, using signed minors and explicit sets of local words.

\clearpage

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}